\documentclass[a4paper, 11pt, reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm,array,booktabs,graphicx}
\usepackage{needspace}
\usepackage[hidelinks]{hyperref}
\theoremstyle{plain}
\newtheorem{Thm}{Theorem}[section]
\newtheorem{Lem}[Thm]{Lemma}
\newtheorem{Prop}[Thm]{Proposition}
\newtheorem{Cor}[Thm]{Corollary}
\theoremstyle{definition}
\newtheorem{Def}[Thm]{Definition}
\newtheorem{Rem}[Thm]{Remark}
\newtheorem{Exa}[Thm]{Example}
\numberwithin{equation}{section}

\newcommand{\Z}{\mathbb Z}

\newcommand{\Ric}{\operatorname{Ric}}
\newcommand{\Cay}{\operatorname{Cay}}
\newcommand{\W}{\mathcal W_1}
\newcommand{\Lam}{\Lambda}
\newcommand{\gen}{\mathcal L}
\newcommand{\Id}{\mathrm{Id}}
\newcommand{\one}{\mathbf 1}
\newcommand{\lamp}[1]{\widehat{#1}}
\newcommand{\graph}{\mathcal G}
\newcommand{\Lip}{\mathrm{Lip}}
\newcommand{\LL}{\operatorname{LL}}

\begin{document}

\title[Lamplighter graphs have negative curvature]{Lamplighter graphs have negative\\ Ollivier--Ricci and Bakry--\'Emery curvature}
\author{Kazuki Okamura}
\date{\today}
\address{Department of Mathematics, Faculty of Science, Shizuoka University, 836, Ohya, Suruga-ku, Shizuoka, 422-8529, JAPAN.}
\email{okamura.kazuki@shizuoka.ac.jp}

\begin{abstract}
In this paper, we consider the standard change-or-move lamplighter graph with base graph $B$ and lamp graph $H$, where $B$ and $H$ are connected, locally finite, simple graphs each with at least two vertices.
We do not assume any group structure or regularity of $B$ and $H$.
We show that the normalized simple random walk on the lamplighter graph has non-negative Ollivier--Ricci curvature only in the case that $B=H=K_2$, and in this case the lamplighter graph is the cycle $C_8$ and the curvature is zero.
The same classification holds for the Bakry--\'Emery curvature, for the combinatorial Laplacian and for the normalized Laplacian separately.
If both $B$ and $H$ are regular, then we give exact formulas of the Ollivier--Ricci curvatures for the two types of edges, and if furthermore both $B$ and $H$ are triangle-free, then the Bakry--\'Emery curvature for the combinatorial Laplacian is equal to $2-\deg H-\deg B$.
Our proofs depend on explicit Lipschitz functions and on the structure of the ball of radius two in the lamplighter graph.
The standard lamplighter groups are contained in our framework as special cases.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Motivation}

Discrete curvature is a notion for studying random walks on graphs by analytic properties which are analogous to those derived from the Ricci curvature of a Riemannian manifold.
It does not require an embedding of a graph into a smooth space, and is defined in terms of the graph distance, the transition probabilities, and the Laplacian.
Lower bounds of the curvature connect local properties of a random walk with global estimates such as diffusion estimates, functional inequalities, and convergence to equilibrium \cite{Ollivier,KKRT,MW}.
Hence, by computing the curvature, we can see which analytic tools are available for a given graph and a given random walk on it.

In this paper, we consider two notions of discrete curvature.
The Ollivier--Ricci curvature compares the distributions of the random walks started at two nearby vertices in terms of the $L^1$-Wasserstein distance, which is the minimum of the expected distance over all couplings.
In its infinitesimal form due to Lin, Lu, and Yau \cite{LLY,MW}, the non-negativity of the global lower bound of the curvature means that the heat semigroup does not increase the Wasserstein distance between two initial point masses.
On the other hand, the Bakry--\'Emery curvature for the normalized generator is defined in terms of the local squared gradient $\Gamma(f)$ and its iterated form $\Gamma_2(f)$.
Its non-negativity means that the inequality $\Gamma_2(f)\ge0$ holds for every function $f$.
For the normalized walk, the non-negativity yields the heat-gradient estimate $\Gamma(P_tf)\le P_t\Gamma(f)$.
See, e.g., \cite[Corollary~3.3]{LL}.
This approach also gives relations between spectral and isoperimetric quantities such as the discrete Buser inequalities in \cite{KKRT}.

Lamplighter graphs are natural examples for comparing these two curvature conditions.
A state of a lamplighter graph consists of a lamp configuration and the position of a walker on a base graph.
The lamps record the information of the sites which the walker has visited, and hence the convergence of the whole chain depends on more than the displacement of the walker.
Lamplighter chains are an important family of examples in the study of random walks on groups and of mixing times \cite{PR,DKN}.
It is therefore natural to ask whether the analytic tools derived from non-negative curvature are available for them.
In order to answer this question, we first need to determine the curvature of the lamplighter kernel under consideration.

\subsection{Main results}

This paper deals with the standard change-or-move lamplighter graph.
In this graph, one step either changes the lamp at the current position of the walker or moves the walker without changing any lamp.
We allow the base graph $B$ and the lamp graph $H$ to be arbitrary connected locally finite simple graphs each with at least two vertices.
Our main result is Theorem~\ref{thm:main}, which states that the curvature is non-negative only in the case that $B=H=K_2$, and in this case the lamplighter graph is the cycle $C_8$ and its curvature is zero.
This classification holds for the infinitesimal Ollivier--Ricci curvature of the normalized simple random walk, and also for the Bakry--\'Emery curvature of the normalized Laplacian and that of the combinatorial Laplacian separately.
We do not assume any regularity or group structure.

If both $B$ and $H$ are regular, then we obtain more precise results.
Theorem~\ref{thm:or-regular} gives exact formulas of the curvatures of each lamp edge and each moving edge in terms of the curvature of the corresponding factor and the two degrees.
If both $B$ and $H$ are triangle-free and their degrees are $p$ and $q$, then the Bakry--\'Emery curvature for the combinatorial Laplacian is equal to $2-p-q$, which is the smallest possible value for $(p+q)$-regular graphs.
In particular, the non-negativity of the curvatures of the two factors is not necessarily inherited by the lamplighter graph, even in the case of binary lamps over the two-dimensional lattice.
The restriction that the walker can change the lamp only at its current position is essential.
Our proofs clarify its effect by Lipschitz test functions and the structure of the ball of radius two, and we do not need to construct the whole configuration space.

We now explain the analytic meanings of the negativity of the curvatures.
If the Ollivier--Ricci curvature of an edge $z\sim w$ is negative, then there exists a $1$-Lipschitz test function for which Lemma~\ref{lem:test} implies that
\[
 \W(P_t(z,\cdot),P_t(w,\cdot))>d(z,w)
 \qquad\text{for every sufficiently small }t>0.
\]
That is, even the optimal coupling cannot prevent the expected distance between the two walkers from increasing at the initial stage.
For the normalized generator, if a finitely supported function $f$ satisfies $\Gamma_2(f)(z)<0$, then it holds that
\[ P_t\Gamma(f)(z)-\Gamma(P_t f)(z)  = 2t\Gamma_2(f)(z)+O(t^2) < 0 \]
for every sufficiently small $t>0$, and hence the heat-gradient estimate for non-negative curvature fails at the state $z$.
This expansion is valid for the generator with jump rate one even if the degrees of vertices are unbounded.
For the combinatorial Laplacian, we state our conclusions directly as the failure of the local inequality $CD(0,\infty)$.
We remark that the negativity of the global curvature means the existence of such an edge or such a state, and does not mean the negativity at every edge or every state.
In finite examples, these local phenomena do not contradict the convergence to equilibrium.
They show that the global estimates derived from non-negative curvature, such as the contraction \eqref{eq:global-contraction} with $K=0$ and the heat-gradient estimate above, are not available for this kernel.

For infinite base groups, the recent polynomial growth theorem for non-negatively curved transitive graphs \cite{BHM} gives another obstruction to the non-negativity of the Ollivier--Ricci curvature for every finite symmetric generating set.
On the other hand, our local arguments are also applicable to finite base graphs and non-transitive graphs, and give explicit values of the curvatures and explicit test functions.
We also emphasize that the choice of the kernel is important.
Switch--walk--switch chains have transition probabilities and support graphs different from those of the change-or-move walk.
We deal with them separately and give a direct computation of negative curvature in the two-dimensional case.

We also remark that the negativity of the curvature does not mean that the lamplighter graph is negatively curved in the large-scale sense.
In Section~\ref{sec:remarks}, we show that $\LL(B,H)$ is {\it not} Gromov hyperbolic if $B$ is infinite, and that, if $B$ is finite, $\LL(B,H)$ is $\delta$-hyperbolic only if $\delta\ge\operatorname{diam}(B)+1$.
The obstruction is a pair of long geodesics with the same endpoints, which is obtained from the fact that the changes of the lamps at two distant positions can be performed in either order.

\subsection{Organization of this paper}

In Section~\ref{sec:setting}, we give the definitions and state the main result.
Sections~\ref{sec:OR} and~\ref{sec:be} are devoted to the computations of the Ollivier--Ricci curvature and the Bakry--\'Emery curvature respectively, and contain the proofs of the main result.
In Section~\ref{sec:examples}, we give examples and compare the lamplighter graphs with free products, and in Section~\ref{sec:table}, we give the numerical values.
Finally, in Section~\ref{sec:remarks}, we discuss other generating sets, Gromov hyperbolicity, and switch--walk--switch kernels.

\section{Setting and main result}\label{sec:setting}

\subsection{The standard lamplighter graph}

Throughout this paper, we let $B$ and $H$ be connected, locally finite, undirected simple graphs each with at least two vertices.
We call $B$ the base graph and $H$ the lamp graph.
We fix a reference state $a_*\in V(H)$.
A lamp configuration is a map $\eta\colon V(B)\to V(H)$ such that $\eta(v)=a_*$ for all but finitely many $v$.
For $x\in V(B)$ and $b\in V(H)$, we let $\eta^{x\to b}$ be the configuration obtained by replacing $\eta(x)$ with $b$.

The \emph{standard change-or-move lamplighter graph}
$\graph=\LL(B,H)$ is the graph whose vertices are $z=(\eta,x)$ and whose edges are of the following two types:
\begin{align*}
 (\eta,x)&\sim(\eta^{x\to b},x) &&\text{if }\eta(x)\sim_H b
 &&\text{(lamp edge)},\\
 (\eta,x)&\sim(\eta,y) &&\text{if }x\sim_B y
 &&\text{(moving edge)}.
\end{align*}
That is, one step either changes the lamp at the current position or moves the lamplighter, and does not do both.
We see that $\graph$ is connected and locally finite.
We let
\[
 p(a)=\deg_H(a),\qquad q(x)=\deg_B(x),\qquad
 d_{\graph}(\eta,x)=p(\eta(x))+q(x).
\]
Here $d_{\graph}(z)$ denotes the degree of $z$.
We denote the graph distance on $\graph$ by $d(z,w)$, and the graph distances on $H$ and $B$ by $d_H$ and $d_B$ respectively.
If $H$ is $p$-regular and $B$ is $q$-regular, then $\graph$ is $D$-regular, where $D=p+q$.

We consider the normalized simple random walk
\[
 P(z,w)=\frac{\one_{\{z\sim w\}}}{d_{\graph}(z)},\qquad
 \gen=P-\Id,\qquad P_t=e^{t\gen}.
\]
Since its jump rate is one, this continuous-time chain does not explode even if the degrees are unbounded.
We also use the combinatorial Laplacian
\[
 \Delta f(z)=\sum_{w\sim z}(f(w)-f(z))
             =d_{\graph}(z)\gen f(z).
\]
All the assertions below concerning the curvature for $\Delta$ are local algebraic statements, and we do not need any non-explosion assumption for the walk with variable rates associated with $\Delta$.

\subsection{Curvature conventions}
For probability measures with finite first moments, we denote by $\W$ the $L^1$-Wasserstein distance with respect to the unweighted graph distance $d$.
We say that $f$ is $1$-Lipschitz if $|f(z)-f(w)|\le d(z,w)$ for every $z,w$.
We remark that it suffices to check this inequality for edges.

\begin{Def}[Infinitesimal Ollivier--Ricci curvature]\label{def:ollivier}
For distinct vertices $z,w$, we let $\mu_z^t=(1-t)\delta_z+tP(z,\cdot)$,
$0\le t\le1$, and
\[
 \kappa(z,w)=\lim_{t\downarrow0}\frac{1}{t}
   \left(1-\frac{\W(\mu_z^t,\mu_w^t)}{d(z,w)}\right),
 \qquad
 \kappa(\graph)=\inf_{z\sim w}\kappa(z,w).
\]
\end{Def}

This is the convention of Lin, Lu, and Yau, that is, the infinitesimal Ollivier--Ricci curvature \cite{Ollivier,LLY,MW}.
We use the same convention for $H$ and $B$ with their own normalized simple random walks, and denote the corresponding curvatures by $\kappa_H$ and $\kappa_B$.
By \cite[Theorem~2.1]{MW}, we have the variational characterization
\begin{equation}\label{eq:variational}
 \kappa(z,w)=
 \inf_{\substack{\Lip(f)\le1\\ f(z)-f(w)=d(z,w)}}
 \frac{\gen f(w)-\gen f(z)}{d(z,w)}.
\end{equation}
In particular, the limit in Definition~\ref{def:ollivier} exists.
The infimum over edges is equal to the infimum over all pairs of distinct vertices.
By \cite[Theorem~3.8]{MW}, the global lower bound has the following equivalent formulation in terms of the semigroup:
\begin{equation}\label{eq:global-contraction}
 \begin{gathered}
 \kappa(\graph)\ge K
 \quad\Longleftrightarrow\\
 \W(P_t(z,\cdot),P_t(w,\cdot))\le e^{-Kt}d(z,w)
 \quad\text{for all }z,w\text{ and }t\ge0.
 \end{gathered}
\end{equation}
For this walk with jump rate one, the assumptions needed for this formulation hold even if the degrees of vertices are unbounded.

\begin{Rem}[Local curvature versus a fixed-pair contraction rate]
We remark that the local quantity $\kappa(z,w)$ in Definition~\ref{def:ollivier} is an infinitesimal quantity.
It should not be defined as the largest exponential contraction rate which is valid for the fixed pair $z,w$ and for every time.
The equivalence \eqref{eq:global-contraction} concerns a bound which is uniform in all pairs, and it does not identify these two quantities for a fixed pair.
\end{Rem}

For $A=\Delta$ or $A=\gen$, we define
\begin{align*}
 \Gamma_A(f,g)&=\tfrac12\bigl(A(fg)-fAg-gAf\bigr),\qquad
 \Gamma_A(f)=\Gamma_A(f,f),\qquad
 \\
 \Gamma_{2,A}(f)&=\tfrac12 A\Gamma_A(f)-\Gamma_A(f,Af).
\end{align*}

\begin{Def}[Bakry--\'Emery curvature]\label{def:ric}
We define the local and global curvature bounds for $A$ by
\[
 \Ric_A(z)=\inf_{\Gamma_A(f)(z)>0}
          \frac{\Gamma_{2,A}(f)(z)}{\Gamma_A(f)(z)},
 \qquad
 \Ric_A(\graph)=\inf_{z\in V(\graph)}\Ric_A(z).
\]
Equivalently, $CD(K,\infty)$ for $A$ means that
$\Gamma_{2,A}(f)(z)\ge K\Gamma_A(f)(z)$ for every $f$ and $z$.
\end{Def}

The convention of Klartag, Kozma, Ralli, and Tetali \cite{KKRT} is $\Ric_\Delta$, and the convention of Lin and Yau \cite{LY} for the normalized Laplacian is $\Ric_{\gen}$.
If $\graph$ is $D$-regular, then
\begin{equation}\label{eq:regular-scaling}
 \Gamma_{\gen}=D^{-1}\Gamma_\Delta,
 \qquad \Gamma_{2,\gen}=D^{-2}\Gamma_{2,\Delta},
 \qquad \Ric_{\gen}=D^{-1}\Ric_\Delta.
\end{equation}
If $\graph$ is not regular, then the second and third identities do not hold even if we replace $D$ with $d_{\graph}(z)$ pointwise.
Hence we prove the results for non-regular graphs separately for the two operators.

\subsection{Main result}

\begin{Thm}[Classification]\label{thm:main}
Let $\graph=\LL(B,H)$ be the standard lamplighter graph. Then, the following four conditions are equivalent: \\
(i) $\kappa(\graph)\ge0$ for the normalized simple random walk. \\
(ii) $\Ric_\Delta(\graph)\ge0$. \\
(iii) $\Ric_{\gen}(\graph)\ge0$. \\
(iv) $B\cong H\cong K_2$. \\
Furthermore, if $B\cong H\cong K_2$, then $\graph\cong C_8$ and the three global curvatures are all zero, and otherwise the three global curvatures are all strictly negative.
\end{Thm}

The assertion for the Ollivier--Ricci curvature is shown in Theorem~\ref{thm:or-general}, and the two assertions for the Bakry--\'Emery curvature are shown in Theorem~\ref{thm:be-general}.
We remark that if the factors are not regular, then the negativity of the global curvature means the existence of an edge or a state with negative curvature, and does not mean that every edge or every state has negative curvature.
We do not use any assumption of transitivity, amenability, volume growth, or recurrence.
We also remark that the statements concern the simple unweighted change-or-move graph, and do not concern general weighted lamplighter kernels or switch--walk--switch chains.

\section{Ollivier--Ricci curvature}\label{sec:OR}

Throughout this section, we let $B$ and $H$ be connected, locally finite, simple graphs each with at least two vertices, and let $\graph=\LL(B,H)$ be the standard lamplighter graph.
For a graph $X$, we use the infinitesimal curvature $\kappa_X(u,v)$, and denote its global lower bound by $\kappa(X)$.
In particular, for an edge $u\sim_X v$, the variational formula is
\begin{equation}\label{eq:OR-variational}
 \kappa_X(u,v)
 =-\sup_{\substack{h\in\Lip_1(X)\\h(u)-h(v)=1}}
       \bigl(L_Xh(u)-L_Xh(v)\bigr).
\end{equation}
Here $L_X=P_X-\mathrm{Id}$, $P_X$ is the kernel of the simple random walk on $X$, and $\Lip_1(X)$ is the class of $1$-Lipschitz functions on $X$.
As we explained above, the global lower bound coincides with the optimal uniform exponential contraction rate of the continuous-time semigroup.

\subsection{Lipschitz test functions}
\begin{Lem}\label{lem:test}
Let $\psi$ be a $1$-Lipschitz function and let $z,w$ be vertices such that
$\psi(z)-\psi(w)=d(z,w)>0$. Then,
\begin{equation}\label{eq:test}
 \W(P_t(z,\cdot),P_t(w,\cdot))
 \ge d(z,w)+t\bigl(\gen\psi(z)-\gen\psi(w)\bigr)-2t^2
 \qquad(t\ge0),
\end{equation}
and
\[
 \kappa(z,w)\le-\frac{\gen\psi(z)-\gen\psi(w)}{d(z,w)}.
\]
\end{Lem}
\begin{proof}
By the Kantorovich duality, we have
$\W(P_t(z,\cdot),P_t(w,\cdot))\ge P_t\psi(z)-P_t\psi(w)$.
Since $|\gen\psi|\le1$ and $|\gen^2\psi|\le2$, the remainder term of
\[
 P_t\psi=\psi+t\gen\psi+
 \int_0^t(t-u)P_u\gen^2\psi\,du
\]
is bounded by $t^2$ in absolute value.
We remark that these formulas are valid also for unbounded Lipschitz functions $\psi$, because the expected distance traveled by the walk with jump rate one is at most $t$ and the first generator difference is bounded.
By subtracting the expansions at the two states, we obtain \eqref{eq:test}.
The bound for the curvature also follows directly from \eqref{eq:variational}.
\end{proof}

\subsection{Exact edge curvatures for regular factors}

\begin{Thm}\label{thm:or-regular}
Assume that $H$ is $p$-regular and $B$ is $q$-regular. Let $D=p+q$.
Then, we have the following: \\
(i) Let $a\sim_H b$ be a lamp edge and let $\eta$ be a configuration such that $\eta(x)=a$. Then,
\begin{equation}\label{eq:lampformula}
 \kappa_{\graph}\bigl((\eta,x),(\eta^{x\to b},x)\bigr)
 =\frac{p\,\kappa_H(a,b)-2q}{D}.
\end{equation}
(ii) Let $x\sim_B y$ be a moving edge and let $\eta$ be any configuration. Then,
\begin{equation}\label{eq:moveformula}
 \kappa_{\graph}\bigl((\eta,x),(\eta,y)\bigr)
 =\frac{q\,\kappa_B(x,y)-2p}{D}.
\end{equation}
\end{Thm}

We emphasize that we need neither a group structure nor vertex transitivity in Theorem~\ref{thm:or-regular}.

\begin{proof}
We show both of the two inequalities in each identity by using \eqref{eq:OR-variational}.

We first consider a lamp edge.
Let $A=(\eta,x)$ and $A'=(\eta^{x\to b},x)$, and let
$\psi\in\Lip_1(\graph)$ satisfy $\psi(A)-\psi(A')=1$.
Then, the restriction
\[
 h(c):=\psi(\eta^{x\to c},x),\qquad c\in V(H),
\]
is in $\Lip_1(H)$ and satisfies $h(a)-h(b)=1$.
The contribution of the lamp changes to
$\gen\psi(A)-\gen\psi(A')$ is equal to
$p\bigl(L_Hh(a)-L_Hh(b)\bigr)/D$.
Each of the $q$ moving increments at $A$ is at most $1$, and each of the moving increments at $A'$ is at least $-1$.
Hence,
\[
 \gen\psi(A)-\gen\psi(A')
 \le \frac{p\bigl(L_Hh(a)-L_Hh(b)\bigr)+2q}{D}
 \le \frac{-p\kappa_H(a,b)+2q}{D}.
\]
By taking the supremum over $\psi$, we obtain the lower bound in \eqref{eq:lampformula}.

We now show the upper bound.
Let $h\in\Lip_1(H)$ satisfy $h(a)-h(b)=1$, and let
$\sigma\colon V(H)\to[-1,1]$ be a function such that $\sigma(a)=1$ and
$\sigma(b)=-1$.
For every configuration $\xi$ and every position $z$, we define
\begin{equation}\label{eq:OR-lamp-lift}
 \psi(\xi,z):=h(\xi(x))+d_B(z,x)\sigma(\xi(x)).
\end{equation}
We see that $\psi$ is $1$-Lipschitz.
Indeed, a lamp change at a position other than $x$ does not change the value of $\psi$, a lamp change at $x$ is controlled by $h$ since $d_B(x,x)=0$, and a moving edge changes the value of $\psi$ by at most $|\sigma(\xi(x))|\le1$.
Furthermore, $\psi(A)-\psi(A')=1$.
Every moving increment at $A$ is equal to $1$, and every moving increment at $A'$ is equal to $-1$.
Hence,
\[
 \gen\psi(A)-\gen\psi(A')
 =\frac{p\bigl(L_Hh(a)-L_Hh(b)\bigr)+2q}{D}.
\]
By taking the supremum over $h$, we obtain \eqref{eq:lampformula}.
We remark that we do not need the attainment of the supremum.

We next consider a moving edge.
Let $A=(\eta,x)$ and $C=(\eta,y)$.
Let $\psi\in\Lip_1(\graph)$ satisfy $\psi(A)-\psi(C)=1$.
Then, the restriction $h(z):=\psi(\eta,z)$ is in $\Lip_1(B)$ and satisfies $h(x)-h(y)=1$.
The contribution of the moves to
$\gen\psi(A)-\gen\psi(C)$ is equal to
$q\bigl(L_Bh(x)-L_Bh(y)\bigr)/D$.
Since the absolute value of each lamp increment is at most $1$, we have
\[
 \gen\psi(A)-\gen\psi(C)
 \le\frac{q\bigl(L_Bh(x)-L_Bh(y)\bigr)+2p}{D}
 \le\frac{-q\kappa_B(x,y)+2p}{D}.
\]
This shows the lower bound in \eqref{eq:moveformula}.
Conversely, let $h\in\Lip_1(B)$ satisfy $h(x)-h(y)=1$, and define
\begin{equation}\label{eq:OR-move-lift}
 \psi(\xi,z):=h(z)
       +\mathbf{1}_{\{\xi(x)\ne\eta(x)\}}
       -\mathbf{1}_{\{\xi(y)\ne\eta(y)\}}.
\end{equation}
The moving edges are controlled by $h$, and a lamp edge changes at most one of the two indicators by at most $1$.
Hence $\psi\in\Lip_1(\graph)$.
Every lamp change at $A$ increases $\psi$ by $1$, and every lamp change at $C$ decreases $\psi$ by $1$.
Therefore,
\[
 \gen\psi(A)-\gen\psi(C)
 =\frac{q\bigl(L_Bh(x)-L_Bh(y)\bigr)+2p}{D}.
\]
By taking the supremum over $h$, we obtain \eqref{eq:moveformula}.
\end{proof}

\begin{Cor}\label{cor:ollivier}
Under the assumptions of Theorem~\ref{thm:or-regular}, the curvature of every lamp edge is at most $(p+1-2q)/D$, and the curvature of every moving edge is at most $(q+1-2p)/D$.
Hence,
\begin{equation}\label{eq:OR-regular-global}
 \kappa(\graph)
 \le-\frac{\max\{2q-p-1,\,2p-q-1\}}{D}
 \le-\frac{D-2}{2D}.
\end{equation}
In particular, if $D\ge3$, then $\kappa(\graph)<0$.
If $D=2$, then $H=B=K_2$, $\graph$ is the cycle $C_8$, and
$\kappa(\graph)=0$.
\end{Cor}

\begin{proof}
Let $u\sim v$ be an edge of an $r$-regular simple graph.
Then, the function $h=\mathbf{1}_{\{u\}}$ is $1$-Lipschitz and satisfies $h(u)-h(v)=1$ and $Lh(u)-Lh(v)=-1-1/r$.
Hence $\kappa(u,v)\le(r+1)/r$.
We apply this bound to the two factors in Theorem~\ref{thm:or-regular}.
The second inequality in \eqref{eq:OR-regular-global} follows from the fact that the maximum of two numbers is at least their average.
If $D=2$, then $H=B=K_2$ by the connectedness.
Every edge of $K_2$ has curvature $2$, and hence Theorem~\ref{thm:or-regular} implies that every edge of $\graph=C_8$ has curvature zero.
\end{proof}

\subsection{General locally finite factors}

The degree of $(\eta,x)$ is $q(x)+p(\eta(x))$, where
$q(x)=\deg_B(x)$ and $p(a)=\deg_H(a)$.
Since this degree depends on the state, the denominators in the above computations change.
However, the conclusion that the global curvature is negative remains valid without the regularity assumption.

\begin{Lem}\label{lem:OR-irregular-witnesses}
We have the following: \\
(i) Let $a\sim_H b$, $\eta(x)=a$, $r=p(a)$, $s=p(b)$, and $q=q(x)$.
Then,
\begin{equation}\label{eq:OR-irregular-lamp}
 \kappa_{\graph}\bigl((\eta,x),(\eta^{x\to b},x)\bigr)
 \le-\left(\frac{q-1}{q+r}+\frac{q-s}{q+s}\right).
\end{equation}
(ii) Let $x\sim_B y$ and let $\eta$ be a configuration such that
$\eta(x)=\eta(y)=a$. Let $p=p(a)$, $q_x=q(x)$, and $q_y=q(y)$.
Then,
\begin{equation}\label{eq:OR-irregular-move}
 \kappa_{\graph}\bigl((\eta,x),(\eta,y)\bigr)
 \le-\left(\frac{p-q_x}{p+q_x}+\frac{p-1}{p+q_y}\right).
\end{equation}
\end{Lem}

\begin{proof}
(i) Let
\[
 \sigma(c)=
 \begin{cases}-1,&c=b,\\1,&c\ne b,\end{cases}
 \qquad
 \psi(\xi,z)=\bigl(\tfrac12+d_B(z,x)\bigr)\sigma(\xi(x)).
\]
In the same manner as the verification of \eqref{eq:OR-lamp-lift} for each edge, we see that $\psi$ is $1$-Lipschitz.
Let $A=(\eta,x)$ and $A'=(\eta^{x\to b},x)$.
Then, $\psi(A)-\psi(A')=1$.
At $A$, one lamp change decreases $\psi$ by $1$, the other lamp changes do not change $\psi$, and all of the $q$ moves increase $\psi$ by $1$.
At $A'$, all of the $s$ lamp changes increase $\psi$ by $1$, and all of the $q$ moves decrease $\psi$ by $1$.
Hence,
\[
 \gen\psi(A)=\frac{q-1}{q+r},\qquad
 \gen\psi(A')=\frac{s-q}{q+s},
\]
and \eqref{eq:OR-irregular-lamp} follows.

(ii) We use \eqref{eq:OR-move-lift} with $h=\mathbf{1}_{\{x\}}$.
At $(\eta,x)$, each of the $p$ lamp changes increases $\psi$ by $1$, and each of the $q_x$ moves decreases $\psi$ by $1$.
At $(\eta,y)$, each lamp change decreases $\psi$ by $1$, the move to $x$ increases $\psi$ by $1$, and the other moves do not change $\psi$.
Hence,
\[
 \gen\psi(\eta,x)=\frac{p-q_x}{p+q_x},\qquad
 \gen\psi(\eta,y)=\frac{1-p}{p+q_y},
\]
and \eqref{eq:OR-irregular-move} follows.
\end{proof}

\begin{Thm}\label{thm:or-general}
Let $B$ and $H$ be connected, locally finite, simple graphs each with at least two vertices.
Then, $\kappa(\LL(B,H))<0$ unless $H=B=K_2$, and $\kappa(\LL(B,H))=0$ if $H=B=K_2$.
More precisely, we have the following: \\
(i) Assume that the degrees of both $B$ and $H$ are bounded. Let
\[
 p_*:=\max_{a\in V(H)}p(a),\qquad
 q_*:=\max_{x\in V(B)}q(x),\qquad D_*:=p_*+q_*.
\]
Then,
\begin{equation}\label{eq:OR-general-bounded}
 \kappa(\LL(B,H))
 \le-\frac{\max\{2q_*-p_*-1,\,2p_*-q_*-1\}}{D_*}
 \le-\frac{D_*-2}{2D_*}.
\end{equation}
(ii) Assume that the degrees of $B$ or $H$ are unbounded. Then,
\begin{equation}\label{eq:OR-general-unbounded}
 \kappa(\LL(B,H))=-2.
\end{equation}
\end{Thm}

\begin{proof}
(i) Let $x\in V(B)$ satisfy $q(x)=q_*$, and let $a\sim_H b$ be any lamp edge.
Since $p(a),p(b)\le p_*$, the drift in
\eqref{eq:OR-irregular-lamp} satisfies
\[
 \frac{q_*-1}{q_*+p(a)}
       +\frac{q_*-p(b)}{q_*+p(b)}
 \ge\frac{2q_*-p_*-1}{q_*+p_*}.
\]
Here we used that the first term decreases as its denominator increases since $q_*-1\ge0$, and that the second term is decreasing in $p(b)$.
Next, let $a\in V(H)$ satisfy $p(a)=p_*$, and let $x\sim_B y$ be any edge of $B$.
We take a configuration $\eta$ such that $\eta(x)=\eta(y)=a$.
Since $q(x),q(y)\le q_*$, the drift in
\eqref{eq:OR-irregular-move} satisfies
\[
 \frac{p_*-q(x)}{p_*+q(x)}
       +\frac{p_*-1}{p_*+q(y)}
 \ge\frac{2p_*-q_*-1}{p_*+q_*}.
\]
By combining these two bounds, we obtain \eqref{eq:OR-general-bounded}.
If $D_*>2$, then the right-hand side of \eqref{eq:OR-general-bounded} is strictly negative.
If $D_*=2$, then both factors are connected $1$-regular graphs and hence are equal to $K_2$, and Corollary~\ref{cor:ollivier} is applicable.

(ii) For every graph and the simple random walk with jump rate one on it, we have $|Lh|\le1$ for every $h\in\Lip_1$.
Hence \eqref{eq:OR-variational} implies that
$\kappa(u,v)\ge-2$ for every edge, and hence
$\kappa(\LL(B,H))\ge-2$.
If the degrees of $B$ are unbounded, then we fix any lamp edge $a\sim_H b$ and let $q(x)\to\infty$ in \eqref{eq:OR-irregular-lamp}.
Then, the quantity in the parentheses converges to $2$, and hence
$\kappa(\LL(B,H))\le-2$.
If the degrees of $H$ are unbounded, then we fix any edge $x\sim_B y$ of $B$ and let $p(a)\to\infty$ in \eqref{eq:OR-irregular-move}, and we obtain the same conclusion.
This shows \eqref{eq:OR-general-unbounded}.
\end{proof}

\begin{Rem}\label{rem:OR-local-not-group}
In the above proofs, we used only the distinction between a lamp change at the current position and a move which does not change any lamp.
We did not use the multiplication or the translations of the factors.
The exceptional case also explains the reason why we assume that both factors have at least two vertices.
If one of the factors consists of a single vertex, then the lamplighter graph is reduced to the other factor.
We emphasize that these assertions concern the standard change-or-move kernel, and do not concern switch--walk--switch kernels.
\end{Rem}

\section{Bakry--\'Emery curvature}\label{sec:be}

The arguments in this section depend only on the local structure of the change-or-move graph.
In particular, we do not require that the factors are Cayley graphs.
We distinguish the unnormalized graph Laplacian $\Delta$ from the generator $\gen=P-\mathrm{Id}$ of the simple random walk.
If the graph is not regular, then these two operators are not constant multiples of each other.

\Needspace{6\baselineskip}
\subsection{Two local identities}

\begin{Lem}\label{lem:be-identities}
Let $X$ be a locally finite simple graph, let $z$ be a vertex of $X$ with positive degree, and let $f$ be a function on $V(X)$ such that $f(z)=0$.
Let $d_v=\deg_X(v)$.
Then, for the unnormalized graph Laplacian,
\begin{align}
 2\Gamma_{2,\Delta}(f)(z)
 &=\left(\sum_{v\sim z}f(v)\right)^2
   -\frac12\sum_{v\sim z}(d_z+d_v)f(v)^2 \notag\\
 &\quad+\frac12\sum_{v\sim z}\sum_{u\sim v}
                  \bigl(f(u)-2f(v)\bigr)^2,
 \label{eq:be-unnormalized-identity}
\end{align}
and for the generator $\gen=P-\mathrm{Id}$ of the simple random walk,
\begin{align}
 2\Gamma_{2,\gen}(f)(z)
 &=(Pf(z))^2-P(f^2)(z) \notag\\
 &\quad+\frac12\sum_vP(z,v)\sum_uP(v,u)
                  \bigl(f(u)-2f(v)\bigr)^2.
 \label{eq:be-normalized-identity}
\end{align}
\end{Lem}

We remark that all the terms in these identities depend only on the values of $f$ on the ball of radius two around $z$ and on the degrees of $z$ and its neighbors.

\begin{proof}
The first identity is the local formula behind \cite[Eq.~(4)]{KKRT}.
Both identities follow from the expansion of
$2\Gamma_{2,A}(f)=A\Gamma_A(f)-2\Gamma_A(f,Af)$.
For the sake of completeness, we give the computation.
Let $S=\sum_{v\sim z}f(v)$.
For $A=\Delta$, the expansion at $z$ gives
\[
 S^2+\frac12\sum_{v\sim z}\sum_{u\sim v}f(u)^2
 -2\sum_{v\sim z}f(v)\sum_{u\sim v}f(u)
 +\frac12\sum_{v\sim z}(3d_v-d_z)f(v)^2.
\]
By completing the squares, we obtain
\eqref{eq:be-unnormalized-identity}.
For $A=\gen$, the corresponding expansion is
\[
 \frac12P(P(f^2))(z)-2P(f\,Pf)(z)
       +P(f^2)(z)+(Pf(z))^2,
\]
and this is equal to the right-hand side of
\eqref{eq:be-normalized-identity} by expanding the squares.
\end{proof}

\begin{Lem}\label{lem:lower}
Let $X$ be a simple $D$-regular graph with $D\ge1$. Then,
\[
 \Ric_\Delta\ge 2-D,
 \qquad
 \Ric_{\gen}\ge\frac{2-D}{D}.
\]
\end{Lem}

\begin{proof}
The return terms $u=z$ in \eqref{eq:be-unnormalized-identity} contribute
$2\sum_{v\sim z}f(v)^2$, and the other square terms and the first term are non-negative.
Since $d_z=d_v=D$, we obtain
\[
 2\Gamma_{2,\Delta}(f)(z)
 \ge(2-D)\sum_{v\sim z}f(v)^2
 =2(2-D)\Gamma_\Delta(f)(z).
\]
Since neither of the two quadratic forms changes by adding a constant to $f$, we may assume that $f(z)=0$ without loss of generality.
Finally, since $\gen=\Delta/D$ on a $D$-regular graph, we have
$\Gamma_{\gen}=\Gamma_\Delta/D$ and
$\Gamma_{2,\gen}=\Gamma_{2,\Delta}/D^2$.
\end{proof}

\subsection{The radius-two structure}

We fix a state $z=(\eta,x)$ of $\graph=\LL(B,H)$ and let $a=\eta(x)$.
Recall that $\eta^{x\to b}$ is the configuration obtained from $\eta$ by replacing its value at $x$ with $b$.
The neighbors of $z$ consist of the lamp neighbors
\[
 z_b=(\eta^{x\to b},x),\qquad b\sim_H a,
\]
and the moving neighbors
\[
 z_y=(\eta,y),\qquad y\sim_B x.
\]
In particular,
\begin{equation}
 \deg_\graph(\eta,x)=\deg_H(\eta(x))+\deg_B(x).
 \label{eq:be-total-degree}
\end{equation}

\begin{Lem}\label{lem:be-local-structure}
The set of vertices at distance two from $z$ is the disjoint union of the following four types: \\
(a) $(\eta^{x\to c},x)$, where $d_H(a,c)=2$; \\
(b) $(\eta^{x\to b},y)$, where $b\sim_H a$ and $y\sim_B x$; \\
(c) $(\eta^{y\to b},y)$, where $y\sim_B x$ and $b\sim_H\eta(y)$; \\
(d) $(\eta,u)$, where $d_B(x,u)=2$. \\
Every common neighbor of $z$ and a vertex of type (a) is a lamp neighbor.
A vertex of type (b) has the unique common neighbor $z_b$ with $z$, and a vertex of type (c) has the unique common neighbor $z_y$ with $z$.
Every common neighbor of $z$ and a vertex of type (d) is a moving neighbor.
Furthermore, there is no edge between a lamp neighbor and a moving neighbor.
The edges among the lamp neighbors are exactly the edges of the subgraph of $H$ induced by $N_H(a)$, and the edges among the moving neighbors are exactly the edges of the subgraph of $B$ induced by $N_B(x)$.
\end{Lem}

\begin{proof}
A path of length two consists of two lamp changes, a lamp change followed by a move, a move followed by a lamp change, or two moves.
By excluding $z$ and its neighbors, these four possibilities give exactly (a)--(d).
In (a), only the lamp at $x$ changes and the final position is $x$.
In (b), only the lamp at $x$ changes and the final position is $y\ne x$.
In (c), only the lamp at the final position $y\ne x$ changes.
In (d), no lamp changes.
Hence the four types are disjoint.

For a vertex of type (b), a common neighbor must perform the specified change at $x$ before the move to $y$, and hence it is $z_b$.
For a vertex of type (c), a common neighbor must first move to $y$, and hence it is $z_y$.
For a vertex of type (a), a moving neighbor cannot return to $x$ and change the lamp at $x$ in one step.
For a vertex of type (d), a lamp neighbor cannot undo its lamp change and reach $u$ in one step.
This shows the assertions for the common neighbors.
The remaining assertions follow directly from the definition of one change-or-move step.
\end{proof}

Let $T_H(a)$ be the number of triangles of $H$ containing $a$, and let $T_B(x)$ be the number of triangles of $B$ containing $x$.
We let
\[
 p=\deg_H(a),\qquad q=\deg_B(x),\qquad D=p+q.
\]
By Lemma~\ref{lem:be-local-structure}, we can define the following function without any group structure:
\begin{equation}
 \begin{split}
 f(z)&=0,\qquad f(z_b)=q,\qquad f(z_y)=-p,\\
 f(u)&=2f(v)\quad
   \text{if }d(z,u)=2\text{ and }v\sim z,\ v\sim u,\\
 f(u)&=0\quad\text{if }d(z,u)\ge3.
 \end{split}
 \label{eq:be-test-function}
\end{equation}
Indeed, all common neighbors of a fixed vertex at distance two have the same value of $f$.
We see that
\begin{equation}
 \sum_{v\sim z}f(v)=0,
 \qquad
 Q:=\sum_{v\sim z}f(v)^2=pq^2+qp^2=Dpq.
 \label{eq:be-test-sums}
\end{equation}
Since the graph is locally finite, $f$ has finite support.

\subsection{Regular factors and sharp bounds}

\begin{Thm}\label{thm:be}
Assume that $H$ is $p$-regular and $B$ is $q$-regular. Let $D=p+q$.
Then, for every state $z=(\eta,x)$,
\begin{equation}
 \Ric_\Delta(z)
 \le 2-D+\frac1D\left(
       \frac qpT_H(\eta(x))+\frac pqT_B(x)\right),
 \label{eq:be-regular-bound}
\end{equation}
and the same bound divided by $D$ holds for $\Ric_{\gen}(z)$.
\end{Thm}

\begin{proof}
We use the function $f$ in \eqref{eq:be-test-function}.
By \eqref{eq:be-test-sums}, the first term in \eqref{eq:be-unnormalized-identity} vanishes and the second term is equal to $-DQ$.
In the double sum, the terms with $u=z$ contribute $2Q$, and the terms with $d(z,u)=2$ vanish.
The remaining terms correspond to the ordered pairs of adjacent neighbors of $z$.
There are $2T_H(\eta(x))$ such ordered pairs of lamp neighbors, and each of them satisfies
$(f(u)-2f(v))^2=q^2$.
There are $2T_B(x)$ ordered pairs of moving neighbors, and each of them satisfies $(f(u)-2f(v))^2=p^2$.
Hence,
\[
 2\Gamma_{2,\Delta}(f)(z)
 =(2-D)Q+T_H(\eta(x))q^2+T_B(x)p^2,
 \qquad
 2\Gamma_\Delta(f)(z)=Q.
\]
By dividing and using $Q=Dpq$, we obtain
\eqref{eq:be-regular-bound}.
Since $\graph$ is $D$-regular, the assertion for the normalized generator follows from $\gen=\Delta/D$.
\end{proof}

\begin{Cor}\label{cor:be-regular}
Under the assumptions of Theorem~\ref{thm:be}, for every state $z$, we have
\[
 \Ric_\Delta(z)\le\frac34(2-D),
 \qquad
 \Ric_{\gen}(z)\le\frac{3(2-D)}{4D}.
\]
Furthermore, if both $H$ and $B$ are triangle-free, then for every state $z$,
\[
 \Ric_\Delta(z)=2-D,
 \qquad
 \Ric_{\gen}(z)=\frac{2-D}{D}.
\]
\end{Cor}

\begin{proof}
Since $T_H(\eta(x))\le p(p-1)/2$ and $T_B(x)\le q(q-1)/2$,
Theorem~\ref{thm:be} implies that
\[
 \Ric_\Delta(z)
 \le 2-D+\frac{2pq-p-q}{2D}
 \le\frac34(2-D),
\]
where we used $2pq\le D^2/2$ in the last inequality.
The bound for the normalized generator follows by dividing by $D$.
If both of the numbers of triangles are zero, then the upper bound in
\eqref{eq:be-regular-bound} coincides with the lower bound in
Lemma~\ref{lem:lower}.
\end{proof}

\subsection{Arbitrary locally finite factors}

\begin{Thm}\label{thm:be-general}
Let $H$ and $B$ be connected locally finite simple graphs each with at least two vertices.
Then,
\[
 \Ric_\Delta(\LL(B,H))\ge0
 \quad\Longleftrightarrow\quad
 \Ric_{\gen}(\LL(B,H))\ge0
 \quad\Longleftrightarrow\quad
 H\cong B\cong K_2.
\]
More precisely, let
\[
 p=\min_{a\in V(H)}\deg_H(a),\qquad
 q=\min_{x\in V(B)}\deg_B(x),\qquad D=p+q.
\]
Then, we have the following: \\
(i) If $D\ge3$, then
\[
 \Ric_\Delta(\LL(B,H))\le\frac34(2-D)<0,
 \qquad
 \Ric_{\gen}(\LL(B,H))\le\frac{3(2-D)}{4D}<0.
\]
(ii) If $D=2$ and $H$ and $B$ are not both $K_2$, then both of the global curvatures are strictly negative.
\end{Thm}

We emphasize that we assume neither regularity nor a group structure in Theorem~\ref{thm:be-general}.

\begin{proof}
Since all degrees are positive integers, the minimum degrees are attained.
Let $a\in V(H)$ and $x\in V(B)$ attain them.
We take a configuration $\eta$ which is equal to $a$ on
$\{x\}\cup N_B(x)$ and is equal to the fixed reference state outside this set.
Since $B$ is locally finite, $\eta$ has finite support even if $a$ is not the reference state.
Let $z=(\eta,x)$, and we use the function $f$ in \eqref{eq:be-test-function}.
The degree of $z$ is $D$.
The degree of a lamp neighbor $z_b$ is $q+\deg_H(b)\ge D$, and the degree of a moving neighbor $z_y$ is $p+\deg_B(y)\ge D$.

We first consider $\Delta$.
By the zero-sum identity in \eqref{eq:be-test-sums} and $\deg_\graph(v)\ge D$ for $v\sim z$, we have
\[
 -\frac12\sum_{v\sim z}
       \bigl(D+\deg_\graph(v)\bigr)f(v)^2\le-DQ.
\]
The return terms and the triangle terms in
\eqref{eq:be-unnormalized-identity} are computed in the same manner as in the proof of Theorem~\ref{thm:be}, and we do not need the regularity for their computation.
Hence,
\begin{equation}
 \frac{\Gamma_{2,\Delta}(f)(z)}{\Gamma_\Delta(f)(z)}
 \le 2-D+\frac1D\left(\frac qpT_H(a)+\frac pqT_B(x)\right)
 \le\frac34(2-D).
 \label{eq:be-general-delta}
\end{equation}

We next consider $\gen$.
In this case, we need to use \eqref{eq:be-normalized-identity} instead of dividing the bound for $\Delta$ by the degree of $z$.
We have $Pf(z)=0$, $P(f^2)(z)=Q/D$, and
$P(z,v)=1/D$ for every $v\sim z$.
All square terms in \eqref{eq:be-normalized-identity} are non-negative.
Since $P(v,u)=1/\deg_\graph(v)\le1/D$ for $u\sim v$, we have
\[
 \begin{split}
 2\Gamma_{2,\gen}(f)(z)
 &\le-\frac QD+
   \frac1{2D^2}\sum_{v\sim z}\sum_{u\sim v}
                   \bigl(f(u)-2f(v)\bigr)^2\\
 &=-\frac QD+\frac{2Q+T_H(a)q^2+T_B(x)p^2}{D^2}.
 \end{split}
\]
By dividing by $2\Gamma_{\gen}(f)(z)=Q/D$, we obtain
\begin{equation}
 \frac{\Gamma_{2,\gen}(f)(z)}{\Gamma_{\gen}(f)(z)}
 \le\frac1D\left[
 2-D+\frac1D\left(\frac qpT_H(a)+\frac pqT_B(x)\right)\right]
 \le\frac{3(2-D)}{4D}.
 \label{eq:be-general-normalized}
\end{equation}
By \eqref{eq:be-general-delta} and
\eqref{eq:be-general-normalized}, we obtain the assertions in the case that $D\ge3$.

It remains to consider the case that $D=2$, that is, $p=q=1$.
Let $b$ be the unique neighbor of $a$ in $H$ and let $y$ be the unique neighbor of $x$ in $B$.
Let
\[
 r=\deg_H(b),\qquad s=\deg_B(y).
\]
The degrees of the two neighbors of $z$ are $1+r$ and $1+s$ respectively.
There is no triangle at $z$, and the test function takes the values $1$ and $-1$ at these two neighbors.
By substituting them into the two identities directly, we obtain the exact ratios
\begin{equation}
 \frac{\Gamma_{2,\Delta}(f)(z)}{\Gamma_\Delta(f)(z)}
       =\frac{2-r-s}{4},
 \qquad
 \frac{\Gamma_{2,\gen}(f)(z)}{\Gamma_{\gen}(f)(z)}
       =-1+\frac1{1+r}+\frac1{1+s}.
 \label{eq:be-leaf-ratios}
\end{equation}
Since $r,s\ge1$, both quantities are non-positive, and both are strictly negative unless $r=s=1$.
If $r=1$, then the adjacent vertices $a$ and $b$ both have degree one, and hence $H\cong K_2$ by the connectedness.
Similarly, if $s=1$, then $B\cong K_2$.
Hence both curvatures are negative unless both factors are $K_2$.
In this exceptional case, the lamplighter graph is connected, has eight vertices, and is $2$-regular, and hence it is $C_8$.
Since $C_8$ is triangle-free, Corollary~\ref{cor:be-regular} implies that the curvatures for both operators are zero.
\end{proof}

\begin{Rem}\label{rem:be-global-versus-pointwise}
Theorem~\ref{thm:be-general} concerns the global infimum of the pointwise curvatures.
If the factors are not regular, then it does not assert that every state has strictly negative curvature.
We also remark that the two bounds in its proof are obtained by separate computations, because the relation
$\Ric_{\gen}=\Ric_\Delta/D$ is available only in the case that the lamplighter graph is $D$-regular.
\end{Rem}

\section{Group specializations and examples}\label{sec:examples}

\subsection{Recovery of the standard wreath-product graph}
Let $\Lambda$ and $G$ be non-trivial groups with finite symmetric generating sets $S_\Lambda\subset\Lambda\setminus\{e_\Lambda\}$ and
$S_G\subset G\setminus\{e_G\}$ respectively.
We let
\[
 H=\Cay(\Lambda,S_\Lambda),\qquad B=\Cay(G,S_G),\qquad a_*=e_\Lambda.
\]
The multiplication of the wreath product $\Lambda\wr G=(\bigoplus_G\Lambda)\rtimes G$ is given by
\[
 (F,x)(J,y)=(F\cdot\tau_xJ,xy),\qquad(\tau_xJ)(g)=J(x^{-1}g).
\]
We denote by $\lambda\delta_g$ the configuration which is equal to $\lambda$ at $g$ and to $e_\Lambda$ elsewhere.
Then, the standard generating set of $\Lambda\wr G$ is
\[
 S=\{\lamp\lambda=(\lambda\delta_{e_G},e_G):\lambda\in S_\Lambda\}
 \ \cup\ \{\lamp s=(\one,s):s\in S_G\},
\]
where $\one$ is the identity configuration.
The right multiplication acts by
\[
 (F,x)\lamp\lambda=(F\cdot\lambda\delta_x,x),\qquad
 (F,x)\lamp s=(F,xs).
\]
Hence $\Cay(\Lambda\wr G,S)$ is exactly $\LL(B,H)$ with
$p=|S_\Lambda|$, $q=|S_G|$, and $D=p+q$, and all the theorems for regular factors above are applicable.
By the left translations, the local Bakry--\'Emery curvature does not depend on the vertex.
On the other hand, the Ollivier--Ricci curvatures of the edges corresponding to different generators may be different.

\begin{Exa}[Binary lamps over lattices and tori]\label{exa:lattice}
Let $H=K_2$ and let $B=\Z^d$ with the nearest-neighbor edges.
Then, $p=1$ and $q=2d$.
Since both factors are triangle-free, we have
\[
 \Ric_\Delta(\graph)=1-2d,\qquad
 \Ric_{\gen}(\graph)=\frac{1-2d}{2d+1}.
\]
The curvatures of the factors are $\kappa_H=2$ and $\kappa_B=0$, and hence
\[
 \kappa_{\rm lamp}=\frac{2-4d}{2d+1},\qquad
 \kappa_{\rm move}=-\frac{2}{2d+1}.
\]
The same values of the Bakry--\'Emery curvature hold for the nearest-neighbor torus $B=\Z_n^d$ with $n\ge4$, and the same values of the Ollivier--Ricci curvature hold for $n\ge6$.
In particular, in the case that $d=2$, the normalized Bakry--\'Emery curvature is $-3/5$, the Ollivier--Ricci curvature of a lamp edge is $-6/5$, and the Ollivier--Ricci curvature of a moving edge is $-2/5$.
The value $1-2d$ for the combinatorial Laplacian is the smallest possible value for $(2d+1)$-regular graphs.
\end{Exa}

\begin{Exa}[A non-regular base]
Let $H=K_2$ and let $B$ be the path with $m\ge3$ vertices.
This base graph is not a Cayley graph.
The maximum degrees are $p_*=1$ and $q_*=2$, and Theorem~\ref{thm:or-general} gives
$\kappa(\graph)\le-2/3$.
Let $x$ be a leaf of $B$.
Then, the neighbor of $x$ has degree two, and the test at a root of degree two in the proof of
Theorem~\ref{thm:be-general} gives
\[
 \Ric_\Delta(\eta,x)\le-\frac14,\qquad
 \Ric_{\gen}(\eta,x)\le-\frac16.
\]
Hence the obstruction to non-negative curvature is not group-theoretic.
More generally, the classification is applicable to every connected locally finite simple base graph equipped with the change-or-move simple random walk, including finite graphs approximating fractals.
\end{Exa}

\subsection{Comparison with free products}\label{subsec:free-product}

Let $\Lambda$, $G$, $S_\Lambda$, $S_G$, and $S$ be as in the beginning of this section, and let $\graph=\Cay(\Lambda\wr G,S)=\LL(B,H)$.
Let $\Lambda*G$ be the free product of $\Lambda$ and $G$, in which we regard $\Lambda$ and $G$ as subgroups, and let
\[
 \graph_*=\Cay(\Lambda*G,\,S_\Lambda\cup S_G).
\]
Let $\Phi\colon\Lambda*G\to\Lambda\wr G$ be the homomorphism such that $\Phi(\lambda)=\lamp\lambda$ for $\lambda\in\Lambda$ and $\Phi(s)=\lamp s$ for $s\in G$, where $\lamp\lambda=(\lambda\delta_{e_G},e_G)$ and $\lamp s=(\one,s)$ for general $\lambda\in\Lambda$ and $s\in G$.
Since $\Lambda\wr G$ is generated by $\{\lamp\lambda:\lambda\in\Lambda\}\cup\{\lamp s:s\in G\}$, the homomorphism $\Phi$ is surjective, and $\Phi$ maps $S_\Lambda\cup S_G$ bijectively onto $S$.
Hence $\Phi$ induces a surjective graph homomorphism from $\graph_*$ onto $\graph$ which maps the $D$ edges at each vertex bijectively onto the $D$ edges at its image.
We denote this graph homomorphism also by $\Phi$.
We denote by $B_r^*(e)$ and $B_r(e)$ the closed balls of radius $r$ around the identity in $\graph_*$ and in $\graph$ respectively, and by $d_*$ and $d$ the graph distances of $\graph_*$ and $\graph$ respectively.
We identify a word in the letters $S_\Lambda\cup S_G$ with the corresponding word in the letters $S$ via $\Phi$.

\begin{Prop}\label{prop:free-product}
We have the following: \\
(i) Every word of length at most seven in the letters $S_\Lambda\cup S_G$ which represents the identity of $\Lambda\wr G$ represents the identity of $\Lambda*G$. \\
(ii) The restriction of $\Phi$ to $B_2^*(e)$ is a bijection onto $B_2(e)$, and we have $d(\Phi(g),\Phi(g'))=d_*(g,g')$ for every $g,g'\in B_2^*(e)$. \\
(iii) For every $\lambda\in S_\Lambda$ and $s\in S_G$,
\[
 \kappa_{\graph}(e,\lamp\lambda)=\kappa_{\graph_*}(e,\lambda),\qquad
 \kappa_{\graph}(e,\lamp s)=\kappa_{\graph_*}(e,s),
\]
and
\[
 \Ric_\Delta(\graph)=\Ric_\Delta(\graph_*),\qquad
 \Ric_{\gen}(\graph)=\Ric_{\gen}(\graph_*).
\]
\end{Prop}

The bound seven in (i) is sharp, because the word $\lamp\lambda\,\lamp s\,\lamp\lambda'\,\lamp s^{-1}\,\lamp\lambda^{-1}\,\lamp s\,\lamp\lambda'^{-1}\,\lamp s^{-1}$ of length eight represents the identity of $\Lambda\wr G$ but not that of $\Lambda*G$.

\begin{proof}
(i) Let $w$ be a word of length at most seven in $S_\Lambda\cup S_G$, and let $g$ be the element of $\Lambda*G$ represented by $w$.
Assume that $g\ne e$.
By the normal form of the free product, $g=x_1x_2\cdots x_k$ with $k\ge1$, where $x_1,\dots,x_k$ belong alternately to $\Lambda\setminus\{e_\Lambda\}$ and $G\setminus\{e_G\}$.
This normal form is obtained from $w$ by multiplying consecutive letters in the same factor and by deleting trivial products, and hence $k\le7$.
Let $\lambda_1,\dots,\lambda_m$ be the factors $x_i$ belonging to $\Lambda$ in this order, and for $1\le j\le m$, let $h_j\in G$ be the product of the factors belonging to $G$ which precede $\lambda_j$.
Since $k\le7$, we have $0\le m\le4$.
By the multiplication rule of $\Lambda\wr G$, we have
\[
 \Phi(g)=\Bigl(\lambda_1\delta_{h_1}\cdot\lambda_2\delta_{h_2}\cdots\lambda_m\delta_{h_m},\ h\Bigr),
\]
where $h$ is the product of all the factors belonging to $G$.
Since two consecutive factors $\lambda_j$ and $\lambda_{j+1}$ are separated by a non-trivial element of $G$, we have $h_j\ne h_{j+1}$ for $1\le j<m$.
If $m=0$, then $g\in G\setminus\{e_G\}$ and $h=g\ne e_G$.
If $1\le m\le3$, then, since $h_1\ne h_2$ and $h_2\ne h_3$, there exists $j$ such that $h_j\ne h_i$ for every $i\ne j$, and the value of the configuration of $\Phi(g)$ at $h_j$ is $\lambda_j\ne e_\Lambda$.
If $m=4$, then $k=7$ and $g=\lambda_1s_1\lambda_2s_2\lambda_3s_3\lambda_4$ with $s_1,s_2,s_3\in G\setminus\{e_G\}$.
If the configuration of $\Phi(g)$ is trivial, then every $h_j$ coincides with some $h_i$ with $i\ne j$, and hence $h_1=h_3$ and $h_2=h_4$, that is, $s_1s_2=s_2s_3=e_G$.
Then, $h=s_1s_2s_3=s_1\ne e_G$.
Therefore $\Phi(g)\ne e$ in every case, and (i) follows.

(ii) Since $\Phi$ is a graph homomorphism, $d(\Phi(g),\Phi(g'))\le d_*(g,g')$ for every $g,g'$.
Let $g,g'\in B_2^*(e)$ and let $k=d(\Phi(g),\Phi(g'))$.
Then, $k\le d_*(g,g')\le4$.
If $k=4$, then $d_*(g,g')=4=k$.
Assume that $k\le3$.
Let $u$ and $u'$ be words of length at most two representing $g$ and $g'$ respectively, and let $v$ be a word of length $k$ in $S$ such that $\Phi(g)v=\Phi(g')$ in $\Lambda\wr G$.
Then, the word $uvu'^{-1}$ has length at most seven and represents the identity of $\Lambda\wr G$.
By (i), it represents the identity of $\Lambda*G$, that is, $gv=g'$ in $\Lambda*G$.
Hence $d_*(g,g')\le k$, and we obtain $d_*(g,g')=k$.
In particular, the restriction of $\Phi$ to $B_2^*(e)$ is injective.
Since every element of $B_2(e)$ is represented by a word of length at most two, which also represents an element of $B_2^*(e)$, the restriction is surjective onto $B_2(e)$.

(iii) Both $\graph_*$ and $\graph$ are $D$-regular.
By Lemma~\ref{lem:be-identities}, the quantities $\Gamma_{A}(f)(e)$ and $\Gamma_{2,A}(f)(e)$ for $A=\Delta,\gen$ are determined by the values of $f$ on the ball of radius two around $e$ and by the adjacency relation among the vertices of this ball.
By (ii), the map $f\mapsto f\circ\Phi$ is a bijection from the functions on $B_2(e)$ onto the functions on $B_2^*(e)$ which preserves these quantities.
Hence $\Ric_A(e)$ coincide for $\graph_*$ and $\graph$, and the assertion for the global curvatures follows from the vertex transitivity.
By Definition~\ref{def:ollivier}, the curvature $\kappa(e,z)$ of an edge is determined by the degrees and by the distances between the vertices of $B_1(e)\cup B_1(z)\subset B_2(e)$, which are preserved by (ii).
This shows the assertion for the Ollivier--Ricci curvature.
\end{proof}

\begin{Rem}\label{rem:raach}
Proposition~\ref{prop:free-product} allows us to use the results of Cushing, Kamtue, Kangaslampi, Liu, M\"unch, and Peyerimhoff \cite{CKKLMP} for the lamplighter graphs.
They consider the Cayley graphs of right angled Artin--Coxeter hybrids, which are the groups defined by a finite generating set, relations of the form $s^{m}=e$ with $m\in\{2,3,4\}$ for some of the generators, and commutator relations $[s,t]=e$ for some pairs of generators.
If $\Lambda$ and $G$ are such groups with respect to $S_\Lambda$ and $S_G$, then so is $\Lambda*G$ with respect to $S_\Lambda\cup S_G$, and \cite[Theorems~2 and~3]{CKKLMP} give the curvatures of $\graph_*$, and hence those of $\graph$, explicitly in terms of the orders of the generators and the commutation relations.
For example, let $\Lambda=\Z_2=\langle a\rangle$ and $G=\Z^d$ with the standard generators $t_1,\dots,t_d$.
In the notation of \cite{CKKLMP}, the graph $H^*$ associated with $\Lambda*G$ has the vertex set $\{a,t_1^{\pm1},\dots,t_d^{\pm1}\}$, in which $t_i^{\pm1}$ and $t_j^{\pm1}$ are adjacent for $i\ne j$ and $a$ is isolated.
Hence \cite[Theorem~2]{CKKLMP} gives $\kappa(e,a)=4/D-2=(2-4d)/(2d+1)$ and $\kappa(e,t_i)=(4+4(d-1))/D-2=-2/(2d+1)$, and \cite[Theorem~3]{CKKLMP} gives $\Ric_\Delta=2-D=1-2d$ since $H^*$ is disconnected, in accordance with Example~\ref{exa:lattice}.
In the same manner, the entries for $\Z_2\wr\Z_3$, $\Z_3\wr\Z$, $\Z_4\wr\Z$ with $S_\Lambda=\{\pm1\}$, $\Z_3\wr\Z^2$, and $\Z_3\wr\Z_2$ in Table~\ref{tab:be} are obtained as the smallest eigenvalues of the curvature matrices in \cite[Theorem~3]{CKKLMP}.

Proposition~\ref{prop:free-product} also shows that the lamplighter graphs are the case of equality of the monotonicity of curvatures under quotients in \cite{CKKLMP}.
The group $\Lambda\wr G$ is the quotient of $\Lambda*G$ by the normal closure of the commutators $[\lambda,s\lambda's^{-1}]$, $\lambda,\lambda'\in\Lambda$, $s\in G\setminus\{e_G\}$, each of which has word length at least eight.
Although $\Lambda\wr G$ is not finitely presented if $G$ is infinite \cite{Baumslag}, \cite[Theorem~25]{CKKLMP}, which is the general form of \cite[Theorem~9]{CKKLMP} for surjective $1$-Lipschitz maps, is applicable to $\Phi\colon\graph_*\to\graph$ with the trivial weights, because $\Phi$ maps the edges at each vertex bijectively.
It shows that $\kappa_{\graph}(\Phi(x),\Phi(y))\ge\kappa_{\graph_*}(x,y)$ for every edge $x\sim y$ of $\graph_*$ and that $\Ric_\Delta(\graph)\ge\Ric_\Delta(\graph_*)$, where we use the fact that both graphs are $D$-regular for the Ollivier--Ricci curvature with respect to the normalized Laplacian.
Proposition~\ref{prop:free-product}~(iii) shows that the equalities hold.
The reason is that the added relators have length at least eight, whereas both curvatures depend only on the ball of radius two.
\end{Rem}

\section{Numerical values for the group examples}\label{sec:table}

In Tables~\ref{tab:be} and~\ref{tab:ollivier}, we give examples of groups, which are regarded as special cases of the results for general graphs.
Unless otherwise stated, we let $S_G=\{\pm e_1,\ldots,\pm e_d\}$ for
$G=\Z^d,\Z_n^d$, and for $\Z_2^k$ this means the set of the $k$ coordinate involutions.
We let $S_\Lambda=\{1\}$ for $\Lambda=\Z_2$ and $S_\Lambda=\{\pm1\}$ for $\Lambda=\Z_m$, $m\ge3$.
The triangular case means that $S_G=\{\pm e_1,\pm e_2,\pm(e_1+e_2)\}$.
We denote the numbers of triangles in the factors by $T_\Lambda$ and $T_G$.

The entries of the Bakry--\'Emery curvature are those for the combinatorial Laplacian, and the corresponding values for the normalized generator are obtained by dividing them by $D$.
They are computed from the quadratic forms on the ball of radius two by eliminating the variables on the sphere of radius two by a Schur complement, that is, as the smallest eigenvalues of the curvature matrices of Cushing, Kamtue, Liu, and Peyerimhoff \cite{CKLP}; see also \cite[Section~3.2]{CKKLMP}.
All the entries are exact.
The entries for triangle-free factors are given by Corollary~\ref{cor:be-regular}, and the other entries are the smallest roots of the characteristic polynomials of the curvature matrices, which we computed by exact rational arithmetic.
The entry for $S_G=\{\pm1,\pm2\}$ is the smallest root of $2x^3-7x^2-17x+56$, and we give its decimal approximation in the table.
The column of the explicit upper bound is also exact.

The entries of the Ollivier--Ricci curvature are exact consequences of Theorem~\ref{thm:or-regular} and the curvatures of the factors.
They also agree with the values obtained by the local transport linear program for
$\mu_z^t=(1-t)\delta_z+tP(z,\cdot)$ at $t=1/2$ and $t=1/4$.
For regular graphs, the corresponding idleness function is linear on
$0\le t\le1/2$ \cite{BCLMP}, and hence this linear program computes the infinitesimal curvature.
For $G=\Z$ with $S_G=\{\pm1,\pm2\}$, we have
$\kappa_B(0,1)=1/2$ and $\kappa_B(0,2)=0$, and hence we need to distinguish the two orbits of moving edges.
We remark that these local computations do not require the whole lamplighter state space, whose size is exponential.

\begin{table}[htbp]
\centering
\small
\resizebox{\textwidth}{!}{
\begin{tabular}{l ccc cc cc}
\hline
$\Lam\wr G$ & $p$ & $q$ & $D$ & $T_\Lam$ & $T_G$ & $\Ric_\Delta(\graph)$ & Theorem~\ref{thm:be} \\
\hline
$\mathbb Z_2\wr\mathbb Z$ & 1 & 2 & 3 & 0 & 0 & $-1$ & $-1$ \\
$\mathbb Z_2\wr\mathbb Z^2$ & 1 & 4 & 5 & 0 & 0 & $-3$ & $-3$ \\
$\mathbb Z_2\wr\mathbb Z^3$ & 1 & 6 & 7 & 0 & 0 & $-5$ & $-5$ \\
$\mathbb Z_2\wr\mathbb Z^4$ & 1 & 8 & 9 & 0 & 0 & $-7$ & $-7$ \\
$\mathbb Z_2\wr\mathbb Z_2$ & 1 & 1 & 2 & 0 & 0 & $0$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z_3$ & 1 & 2 & 3 & 0 & 1 & $(3-\sqrt{41})/4$ & $-5/6$ \\
$\mathbb Z_2\wr\mathbb Z_4$ & 1 & 2 & 3 & 0 & 0 & $-1$ & $-1$ \\
$\mathbb Z_2\wr\mathbb Z_5$ & 1 & 2 & 3 & 0 & 0 & $-1$ & $-1$ \\
$\mathbb Z_2\wr\mathbb Z_6$ & 1 & 2 & 3 & 0 & 0 & $-1$ & $-1$ \\
$\mathbb Z_2\wr\mathbb Z_2^2$ & 1 & 2 & 3 & 0 & 0 & $-1$ & $-1$ \\
$\mathbb Z_2\wr\mathbb Z_2^3$ & 1 & 3 & 4 & 0 & 0 & $-2$ & $-2$ \\
$\mathbb Z_2\wr\mathbb Z$, $S_G=\{\pm1,\pm2\}$ & 1 & 4 & 5 & 0 & 3 & $-2.8680$ & $-57/20$ \\
$\mathbb Z_2\wr\mathbb Z^2$, triangular & 1 & 6 & 7 & 0 & 6 & $-1-\sqrt{15}$ & $-34/7$ \\
$\mathbb Z_2\wr\mathbb Z_5$, $S_G=\mathbb Z_5\setminus\{0\}$ & 1 & 4 & 5 & 0 & 6 & $(1-\sqrt{145})/4$ & $-27/10$ \\
$\mathbb Z_2\wr\mathbb Z_7$, $S_G=\mathbb Z_7\setminus\{0\}$ & 1 & 6 & 7 & 0 & 15 & $-(1+\sqrt{321})/4$ & $-65/14$ \\
$\mathbb Z_3\wr\mathbb Z$, $S_\Lam=\{\pm1\}$ & 2 & 2 & 4 & 1 & 0 & $-2$ & $-7/4$ \\
$\mathbb Z_4\wr\mathbb Z$, $S_\Lam=\{\pm1\}$ & 2 & 2 & 4 & 0 & 0 & $-2$ & $-2$ \\
$\mathbb Z_4\wr\mathbb Z$, $S_\Lam=\mathbb Z_4\setminus\{0\}$ & 3 & 2 & 5 & 3 & 0 & $-3$ & $-13/5$ \\
$\mathbb Z_5\wr\mathbb Z$, $S_\Lam=\mathbb Z_5\setminus\{0\}$ & 4 & 2 & 6 & 6 & 0 & $-4$ & $-7/2$ \\
$\mathbb Z_3\wr\mathbb Z^2$, $S_\Lam=\{\pm1\}$ & 2 & 4 & 6 & 1 & 0 & $-(3+\sqrt{137})/4$ & $-11/3$ \\
$\mathbb Z_3\wr\mathbb Z_2$, $S_\Lam=\{\pm1\}$ & 2 & 1 & 3 & 1 & 0 & $(3-\sqrt{41})/4$ & $-5/6$ \\
\hline
\end{tabular}}
\caption{Bakry--\'Emery curvature $\Ric_\Delta(\graph)$ in the normalization of \cite{KKRT}, and the upper bound of Theorem~\ref{thm:be}. The entry $-2.8680$ is the decimal approximation of the smallest root of $2x^3-7x^2-17x+56$.}
\label{tab:be}
\end{table}

\begin{table}[htbp]
\centering
\small
\resizebox{\textwidth}{!}{
\setlength{\tabcolsep}{4pt}
\begin{tabular}{l cccc}
\hline
$\Lam\wr G$ & $\kappa_{\rm lamp}$ & Lamp bound & $\kappa_{\rm move}$ & $\kappa_G$ \\
\hline
$\mathbb Z_2\wr\mathbb Z$ & $-2/3$ & $-2/3$ & $-2/3$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z^2$ & $-6/5$ & $-6/5$ & $-2/5$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z^3$ & $-10/7$ & $-10/7$ & $-2/7$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z^4$ & $-14/9$ & $-14/9$ & $-2/9$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z_2$ & $0$ & $0$ & $0$ & $2$ \\
$\mathbb Z_2\wr\mathbb Z_3$ & $-2/3$ & $-2/3$ & $1/3$ & $3/2$ \\
$\mathbb Z_2\wr\mathbb Z_4$ & $-2/3$ & $-2/3$ & $0$ & $1$ \\
$\mathbb Z_2\wr\mathbb Z_5$ & $-2/3$ & $-2/3$ & $-1/3$ & $1/2$ \\
$\mathbb Z_2\wr\mathbb Z_6$ & $-2/3$ & $-2/3$ & $-2/3$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z_2^2$ & $-2/3$ & $-2/3$ & $0$ & $1$ \\
$\mathbb Z_2\wr\mathbb Z_2^3$ & $-1$ & $-1$ & $0$ & $2/3$ \\
$\mathbb Z_2\wr\mathbb Z$, $S_G=\{\pm1,\pm2\}$, $s=1$ & $-6/5$ & $-6/5$ & $0$ & $1/2$ \\
$\mathbb Z_2\wr\mathbb Z$, $S_G=\{\pm1,\pm2\}$, $s=2$ & $-6/5$ & $-6/5$ & $-2/5$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z^2$, triangular & $-10/7$ & $-10/7$ & $-2/7$ & $0$ \\
$\mathbb Z_2\wr\mathbb Z_5$, $S_G=\mathbb Z_5\setminus\{0\}$ & $-6/5$ & $-6/5$ & $3/5$ & $5/4$ \\
$\mathbb Z_2\wr\mathbb Z_7$, $S_G=\mathbb Z_7\setminus\{0\}$ & $-10/7$ & $-10/7$ & $5/7$ & $7/6$ \\
$\mathbb Z_3\wr\mathbb Z$, $S_\Lam=\{\pm1\}$ & $-1/4$ & $-1/4$ & $-1$ & $0$ \\
$\mathbb Z_4\wr\mathbb Z$, $S_\Lam=\{\pm1\}$ & $-1/2$ & $-1/4$ & $-1$ & $0$ \\
$\mathbb Z_4\wr\mathbb Z$, $S_\Lam=\mathbb Z_4\setminus\{0\}$ & $0$ & $0$ & $-6/5$ & $0$ \\
$\mathbb Z_5\wr\mathbb Z$, $S_\Lam=\mathbb Z_5\setminus\{0\}$ & $1/6$ & $1/6$ & $-4/3$ & $0$ \\
$\mathbb Z_3\wr\mathbb Z^2$, $S_\Lam=\{\pm1\}$ & $-5/6$ & $-5/6$ & $-2/3$ & $0$ \\
$\mathbb Z_3\wr\mathbb Z_2$, $S_\Lam=\{\pm1\}$ & $1/3$ & $1/3$ & $-2/3$ & $2$ \\
\hline
\end{tabular}}
\caption{Exact infinitesimal Ollivier--Ricci curvatures of edges obtained from Theorem~\ref{thm:or-regular}. The lamp bound is $(p+1-2q)/D$ in Corollary~\ref{cor:ollivier}, and $\kappa_G=\kappa_B(e_G,s)$. The two types of edges for $S_G=\{\pm1,\pm2\}$ are listed separately.}
\label{tab:ollivier}
\end{table}

\clearpage

\section{Further remarks and other kernels}\label{sec:remarks}

\subsection{Changing which lamps may be updated}

The sign of the curvature depends on the graph and the walk, and is not determined by the abstract state space or the group only.
Let $B$ be a finite graph, and assume that one step may change the lamp at any vertex regardless of the position of the lamplighter, or may move the lamplighter.
Then, the resulting graph is the Cartesian product
\[
 H^{\square |V(B)|}\square B.
\]
For Cayley factors, this is realized by
\[
 S'=\{(\lambda\delta_g,e_G):\lambda\in S_\Lambda,\ g\in G\}
       \cup\{\lamp s:s\in S_G\}.
\]
If $\Lambda$ and $G$ are abelian, then this product is also a Cayley graph of the abelian group $\Lambda^G\times G$, and hence it is non-negatively curved in both senses.
Indeed, $\Ric_\Delta\ge0$ by \cite[Theorem~2.3]{KKRT}, and $\kappa\ge0$ follows from the coupling in which the two walkers use the same generator, since this coupling does not increase the distance in an abelian group.
Hence Theorem~\ref{thm:main} cannot be extended to arbitrary rules for updating lamps.

\subsection{Infinite base groups and other generating sets}

For infinite base groups, another global obstruction is available.
Brena, Hutchcroft, and M\"unch \cite[Theorem~1.1 and Remark~1.9]{BHM} showed that a locally finite vertex-transitive graph with non-negative Ollivier--Ricci curvature has polynomial growth, and their result includes the convention of Lin, Lu, and Yau.
If $G$ is infinite and $\Lambda$ is non-trivial, then the finitely generated group $\Lambda\wr G$ has exponential growth.
Indeed, along a simple path of length $n$ in the base, by choosing whether we change each lamp or not independently, we obtain $2^{n+1}$ different configurations within distance $2n+1$ with respect to the standard generating set.
The growth type does not change if we replace a finite generating set with another one.
Therefore,
\[
 \kappa\bigl(\Cay(\Lambda\wr G,S'')\bigr)<0
\]
for every finite symmetric generating set $S''$.
This argument does not need any transience assumption, and is applicable to the cases $G=\Z$ and $G=\Z^2$.

For transient base groups, we can alternatively use the Liouville obstruction in \cite[Theorem~2.1]{JMR}.
Non-negative Ollivier--Ricci curvature of a graph with bounded degrees forces every bounded harmonic function to be constant, whereas lamplighter walks have the non-trivial boundary given by the limiting configurations \cite{KV}.
See also \cite{LP} for finite lamp groups.
However, these global arguments give neither the formulas for edges in Theorem~\ref{thm:or-regular}, nor the classification for finite base graphs, nor the generalization to non-transitive graphs shown in this paper.

\subsection{Gromov hyperbolicity}\label{subsec:hyperbolic}

We regard a connected graph $X$ as a geodesic metric space by identifying each edge with the unit interval.
A geodesic triangle in $X$ consists of three points of $X$ and three geodesics connecting each pair of them.
Let $\delta\ge0$.
We say that a geodesic triangle is $\delta$-slim if each side is contained in the closed $\delta$-neighborhood of the union of the other two sides.
We say that $X$ is $\delta$-hyperbolic if every geodesic triangle in $X$ is $\delta$-slim, and that $X$ is Gromov hyperbolic if it is $\delta$-hyperbolic for some $\delta\ge0$ \cite{Gromov}.
Gromov hyperbolicity is invariant under quasi-isometries between geodesic metric spaces \cite[Chapter~III.H]{BH}.
In particular, whether a Cayley graph of a finitely generated group is Gromov hyperbolic or not does not depend on the choice of the finite generating set, whereas the curvatures considered in this paper do.

In this subsection, we show that the lamplighter graph is not Gromov hyperbolic if the base graph is infinite, and that the constant $\delta$ is at least of the order of the diameter if the base graph is finite.
The obstruction is a pair of long geodesics with the same endpoints which are far from each other.
Such a pair is obtained from the fact that the changes of the lamps at two distant positions can be performed in either order.
For an edge path $A$ of even length $2\ell$, we call the vertex of $A$ at distance $\ell$ from both endpoints along $A$ the midpoint of $A$.
For a vertex $M$ and an edge path $A'$, we let $d(M,A')$ be the minimum of $d(M,w)$ over the vertices $w$ of $A'$.

\begin{Prop}\label{prop:bigon}
Let $B$ and $H$ be connected, locally finite, simple graphs each with at least two vertices, and let $\graph=\LL(B,H)$.
Then, we have the following: \\
(i) Let $x,y\in V(B)$ be vertices such that $R:=d_B(x,y)\ge1$.
Then, there exist two geodesics $A$ and $A'$ in $\graph$ of length $2R+2$ with the same endpoints such that $d(M,A')=R+1$, where $M$ is the midpoint of $A$. \\
(ii) Assume that $B$ is finite and has a Hamiltonian cycle, and let $N=|V(B)|$.
Then, there exist two geodesics $A$ and $A'$ in $\graph$ of length $2N$ with the same endpoints such that $d(M,A')\ge\lceil N/2\rceil-1$, where $M$ is the midpoint of $A$.
\end{Prop}

\begin{proof}
We use the following two facts repeatedly.
A lamp edge changes the lamp at exactly one vertex of $B$, and the lamp at a vertex $v$ of $B$ can be changed only along a lamp edge at the position $v$.
Hence, for two states $(\xi,u)$ and $(\xi',u')$, every path from $(\xi,u)$ to $(\xi',u')$ contains at least $|\{v\in V(B):\xi(v)\ne\xi'(v)\}|$ lamp edges, and its positions form a walk in $B$ from $u$ to $u'$ which visits every vertex $v$ such that $\xi(v)\ne\xi'(v)$.

(i) Let $(x=\gamma_0,\gamma_1,\dots,\gamma_R=y)$ be a geodesic path in $B$.
Let $\eta$ be a configuration, and let $b\in N_H(\eta(x))$ and $b'\in N_H(\eta(y))$, which exist since $H$ is connected and has at least two vertices.
Let $\zeta=(\eta^{x\to b})^{y\to b'}$, $P=(\eta,x)$, and $Q=(\zeta,x)$.
Since $x\ne y$, the configuration $\zeta$ differs from $\eta$ exactly at $x$ and $y$.
Every path from $P$ to $Q$ contains at least two lamp edges, and its positions form a closed walk from $x$ which visits $y$ and hence contains at least $2R$ edges.
Hence $d(P,Q)\ge2R+2$.
Let $A$ be the path
\[
 (\eta,x),\ (\eta^{x\to b},x),\ (\eta^{x\to b},\gamma_1),\ \dots,\ (\eta^{x\to b},y),\
 (\zeta,y),\ (\zeta,\gamma_{R-1}),\ \dots,\ (\zeta,x),
\]
and let $A'$ be the path
\[
 (\eta,x),\ (\eta,\gamma_1),\ \dots,\ (\eta,y),\ (\eta^{y\to b'},y),\
 (\eta^{y\to b'},\gamma_{R-1}),\ \dots,\ (\eta^{y\to b'},x),\ (\zeta,x).
\]
Both of them are paths from $P$ to $Q$ of length $2R+2$.
Hence $d(P,Q)=2R+2$, and both of them are geodesics.
The midpoint of $A$ is $M=(\eta^{x\to b},y)$.
Every vertex of $A'$ is of the form $(\eta,\gamma_k)$ or $(\eta^{y\to b'},\gamma_k)$ with $0\le k\le R$, or is equal to $Q$.
Since the lamp at $x$ of $M$ is $b\ne\eta(x)$, every path from $M$ to $(\eta,\gamma_k)$ or to $(\eta^{y\to b'},\gamma_k)$ contains at least one lamp edge and at least $d_B(y,x)=R$ moving edges.
Since the lamp at $y$ of $M$ is $\eta(y)\ne b'$, every path from $M$ to $Q$ contains at least one lamp edge and at least $R$ moving edges.
Hence $d(M,A')\ge R+1$.
On the other hand, $d(M,Q)\le R+1$ along $A$.
Therefore $d(M,A')=R+1$.

(ii) Let $(v_0,v_1,\dots,v_{N-1},v_0)$ be a Hamiltonian cycle of $B$, where $N\ge3$, and we regard the indices as elements of $\Z_N$.
Let $\eta$ be a configuration, and choose $b_v\in N_H(\eta(v))$ for each $v\in V(B)$.
For $F\subset V(B)$, we let $\eta_F$ be the configuration such that $\eta_F(v)=b_v$ for $v\in F$ and $\eta_F(v)=\eta(v)$ for $v\notin F$.
Let $P=(\eta,v_0)$ and $Q=(\eta_{V(B)},v_0)$.
Every path from $P$ to $Q$ contains at least $N$ lamp edges, and its positions form a closed walk from $v_0$ which visits every vertex of $B$ and hence contains at least $N$ edges.
Hence $d(P,Q)\ge2N$.
For $0\le k\le N$, let $F_k=\{v_0,v_1,\dots,v_{k-1}\}$ and $F'_k=\{v_0,v_{-1},\dots,v_{-(k-1)}\}$, where $F_0=F'_0=\emptyset$.
Let $A$ be the path with $2N+1$ vertices whose $2i$-th vertex is $(\eta_{F_i},v_i)$ for $0\le i\le N$ and whose $(2i+1)$-th vertex is $(\eta_{F_{i+1}},v_i)$ for $0\le i\le N-1$.
That is, along $A$, we change the lamp at the current position and move to the next vertex of the Hamiltonian cycle alternately.
Let $A'$ be the path defined in the same manner along the reversed cycle $(v_0,v_{-1},\dots,v_{-(N-1)},v_0)$, that is, its $2i$-th vertex is $(\eta_{F'_i},v_{-i})$ and its $(2i+1)$-th vertex is $(\eta_{F'_{i+1}},v_{-i})$.
Both of them are paths from $P$ to $Q$ of length $2N$.
Hence $d(P,Q)=2N$, and both of them are geodesics.
Let $k=\lceil N/2\rceil$.
The midpoint $M$ of $A$ is its $N$-th vertex, and its configuration is $\eta_{F_k}$.
Every vertex of $A'$ has the configuration $\eta_{F'_j}$ for some $0\le j\le N$.
Since $\eta_{F_k}$ and $\eta_{F'_j}$ differ exactly on the symmetric difference $F_k\triangle F'_j$, we have
\[
 d(M,A')\ge\min_{0\le j\le N}|F_k\triangle F'_j|.
\]
If $j\le N-k+1$, then the elements of $F'_j$ other than $v_0$ are $v_{N-1},\dots,v_{N-j+1}$, whose indices are at least $N-j+1\ge k$, and hence $F_k\setminus F'_j\supset F_k\setminus\{v_0\}$, which has $k-1$ elements.
If $j\ge N-k+1$, then $F'_j\supset\{v_k,\dots,v_{N-1}\}$, which is disjoint from $F_k$ and has $N-k\ge k-1$ elements.
Hence $|F_k\triangle F'_j|\ge k-1$ for every $0\le j\le N$, and $d(M,A')\ge k-1$.
\end{proof}

\begin{Cor}\label{cor:hyperbolic}
Let $B$ and $H$ be connected, locally finite, simple graphs each with at least two vertices.
Then, we have the following: \\
(i) If $B$ is infinite, then $\LL(B,H)$ is not Gromov hyperbolic. \\
(ii) If $B$ is finite and $\LL(B,H)$ is $\delta$-hyperbolic, then $\delta\ge\operatorname{diam}(B)+1$. \\
(iii) If $B$ is finite, $B$ has a Hamiltonian cycle, and $\LL(B,H)$ is $\delta$-hyperbolic, then $\delta\ge\lceil|V(B)|/2\rceil-1$.
\end{Cor}

\begin{proof}
Let $\graph=\LL(B,H)$, and assume that $\graph$ is $\delta$-hyperbolic.
Let $A$ and $A'$ be geodesics in $\graph$ with the same endpoints $P$ and $Q$, and let $M$ be the midpoint of $A$.
Since $A$, $A'$, and the constant path at $Q$ form a geodesic triangle, $M$ is contained in the closed $\delta$-neighborhood of $A'\cup\{Q\}=A'$.
Since every path from $M$ to a point in the interior of an edge passes through an endpoint of the edge, the distance from $M$ to $A'$ as a subset of the metric space $\graph$ is attained at a vertex of $A'$.
Hence $\delta\ge d(M,A')$.
If $B$ is infinite, then, since $B$ is connected and locally finite, for every $R\ge1$ there exist $x,y\in V(B)$ such that $d_B(x,y)=R$.
Hence (i) follows from Proposition~\ref{prop:bigon}~(i).
The assertion (ii) follows from Proposition~\ref{prop:bigon}~(i) applied to $x,y\in V(B)$ such that $d_B(x,y)=\operatorname{diam}(B)$, and the assertion (iii) follows from Proposition~\ref{prop:bigon}~(ii).
\end{proof}

\begin{Rem}\label{rem:hyperbolic-torus}
Let $B=\Z_n^d$ with the nearest-neighbor edges, where $n\ge3$, and let $H=K_2$.
The torus $\Z_n^d$ has a Hamiltonian cycle.
Indeed, $\Z_n^{d-1}$ has a Hamiltonian path by induction on $d$, and $C_n\square P_M$ has a Hamiltonian cycle for every $n\ge3$ and $M\ge1$, which is obtained by traversing the subgraph $P_M\square P_{n-1}$, where $P_{n-1}$ is $C_n$ with one vertex removed, in a boustrophedon manner along the copies of $P_{n-1}$, and by returning along the remaining copy of $P_M$.
Hence, if $\graph=\LL(B,H)$ is $\delta$-hyperbolic, then $\delta\ge n^d/2-1$ by Corollary~\ref{cor:hyperbolic}~(iii).
On the other hand, $\operatorname{diam}(\graph)\le2n^d+dn$.
Indeed, for two states $(\eta,x)$ and $(\eta',x')$, we move from $x$ to $v_0$, go around a Hamiltonian cycle $(v_0,\dots,v_{n^d-1},v_0)$ and change the lamps at the vertices at which $\eta$ and $\eta'$ differ, and then move from $v_0$ to $x'$.
This path has length at most $2\operatorname{diam}(B)+2n^d\le dn+2n^d$.
Hence the constant $\delta$ is at least of the order of the diameter of $\graph$.
\end{Rem}

\begin{Rem}\label{rem:hyperbolic-groups}
For Cayley graphs, Corollary~\ref{cor:hyperbolic}~(i) is also a consequence of the group structure.
Let $\Lambda$ be a non-trivial group and let $G$ be an infinite group, both of which are finitely generated.
For a non-trivial $\lambda\in\Lambda$, the elements $(\lambda\delta_g,e_G)$, $g\in G$, of $\Lambda\wr G$ commute with each other and generate an infinite abelian subgroup which is not finitely generated, and hence is not virtually cyclic.
Since every infinite abelian subgroup of a hyperbolic group is virtually cyclic \cite{Gromov}, \cite[Chapter~III.$\Gamma$]{BH}, the group $\Lambda\wr G$ is not hyperbolic, and hence none of its Cayley graphs with respect to finite generating sets is Gromov hyperbolic.
We also remark that $\Lambda\wr\Z$ is not finitely presented \cite{Baumslag}, whereas hyperbolic groups are finitely presented.
Corollary~\ref{cor:hyperbolic} does not need the group structure, and gives lower bounds of $\delta$ for finite base graphs.

The Cayley graph of $\Z_q\wr\Z$ with respect to the generating set
\[
 \{\lamp\lambda\,\lamp t:\lambda\in\Z_q\}\cup\{(\lamp\lambda\,\lamp t)^{-1}:\lambda\in\Z_q\},
 \qquad t=1\in\Z,
\]
is the Diestel--Leader graph $DL(q,q)$, that is, the horocyclic product of two $(q+1)$-regular trees \cite{DL,Woess}.
Along an edge of this graph, the lamplighter changes the lamp at the current position and moves simultaneously.
Each factor of the horocyclic product is a tree and hence is $0$-hyperbolic, but $DL(q,q)$ is not Gromov hyperbolic by the quasi-isometry invariance.
\end{Rem}

\begin{Rem}\label{rem:curvature-versus-hyperbolicity}
The negativity of the curvature and Gromov hyperbolicity are independent of each other.
On the one hand, for $K_2\wr\Z^d$ with the standard generating set, every edge has Ollivier--Ricci curvature at most $-2/(2d+1)$ and $\Ric_\Delta=1-2d$ at every vertex by Example~\ref{exa:lattice}, but the graph is not Gromov hyperbolic by Corollary~\ref{cor:hyperbolic}~(i).
Thus, there is no analogue of the fact that a complete simply connected Riemannian manifold whose sectional curvature is bounded from above by a negative constant is Gromov hyperbolic \cite[Chapter~III.H]{BH}.
On the other hand, $\Z$ is a tree and hence is $0$-hyperbolic, whereas its Ollivier--Ricci curvature is zero as in Example~\ref{exa:lattice}.
We remark that if a finitely generated group is hyperbolic and is not virtually cyclic, then it has exponential growth \cite{Gromov}, and hence the Ollivier--Ricci curvature of its Cayley graph with respect to every finite symmetric generating set is negative by \cite{BHM}.
We also remark that the curvatures in this paper are not invariant under quasi-isometries, whereas Gromov hyperbolicity is.
\end{Rem}

\noindent{\bf Use of generative AI} \ This manuscript was prepared by using OpenAI's ChatGPT Astra and Anthropic's Claude Fable.  
The author takes full responsibility for the content and integrity of the publication. \\

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}